\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\title[Club projections on ordinal remainders]{Club projections and the higher-arity mean problem on ordinal remainders}
\author{Y. T. Miah}
\date{23 December 2026}
\hypersetup{pdftitle={Club projections and the higher-arity mean problem on ordinal remainders},pdfauthor={Y. T. Miah}}
\begin{document}
\begin{abstract}
Let $X$ be a separable Hausdorff space containing a cocountable copy of
$[0,\omega_1)$. Every separately continuous operation of positive finite
arity on $X$ is constant or a coordinate projection on the corresponding
power of some closed unbounded subset of that copy. A single closed
unbounded set works for any countable family of operations. On a
common ordinal tail each operation is already constant or a continuous
function of one coordinate, although that function need only fix the
club. It follows
that $X$ has no separately continuous symmetric mean of arity at least
two, answering the higher-arity question of Banakh, Bonnet and Kubi\'s.
More generally, a subgroup of the permutations of the input coordinates
admits an invariant separately continuous idempotent operation exactly
when it fixes a coordinate. The same criterion characterizes retractions
onto the diagonal in the associated finite quotient powers.
\end{abstract}
\maketitle

\section{Introduction}

On the ordinal interval $[0,\omega_1)$ the minimum is a continuous
symmetric operation. It is idempotent: equal inputs return their common
value. What happens when this interval sits inside a \emph{separable}
Hausdorff space and misses only countably many points? In this setting,
Banakh, Gutik and Rajagopalan studied the obstruction to semilattices
and inverse semigroups \cite[Theorem~2 and Problem~5]{BGR2005}.
Banakh, Bonnet and Kubi\'s proved that even a separately continuous
binary mean is impossible. For spaces with a cocountable copy of the closed interval $[0,\omega_1]$,
they also treated every finite arity under
\emph{diagonal continuity}, which controls paths on which several
coordinates move together. Their proof left open whether separate
continuity alone excludes a mean of arity three or more
\cite[Theorem~1, Corollary~1 and Problem~1]{BBK2014}.

We prove a classification of all separately continuous finite operations
on the spaces in that question. Write $\omega_1=[0,\omega_1)$ for the
first uncountable ordinal with its order topology. A subset of $\omega_1$
is a \emph{club} if it is closed and unbounded in $\omega_1$. A subset of
a space is \emph{cocountable} if its complement is at most countable.

\begin{theorem}\label{thm:main}
Let $X$ be a separable Hausdorff space containing a cocountable subspace
homeomorphic to $\omega_1$, and identify that subspace with $\omega_1$.
Let $(f_m)_{m\in I}$ be a countable family of separately continuous maps
\[
 f_m:X^{n_m}\longrightarrow X,\qquad 1\leq n_m<\omega.
\]
There is a club $C\subseteq\omega_1$ such that, for every $m\in I$,
the restriction $f_m|_{C^{n_m}}$ is constant or is one of the coordinate
projections.
\end{theorem}

Compactness of $X$ and closedness of the ordinal copy are unnecessary.
A cocountable copy of $[0,\omega_1]$ suffices, since its endpoint adds
just one point to the complement of $[0,\omega_1)$. A constant on
$C^{n_m}$ can take its value outside the ordinal copy; the theorem
does not assert that $C$ is a subalgebra.

The proof follows the ordinal and dense-set methods of
\cite{BGR2005,BBK2014}. A continuous line on $\omega_1$ is constant
or the inclusion on a club. A countable dense subset supplies a common
club for a family of test lines. Closed \emph{sections} then extend
the dichotomy to every line without assuming joint continuity.
This yields the fixed-coordinate criterion for partial permutation
symmetries and quotient retractions in Section~\ref{sec:means}.

\section{Continuous maps on the ordinal copy}

\begin{lemma}\label{lem:line}
Let $X$ be Hausdorff and contain a cocountable copy of $\omega_1$.
Every continuous $g:\omega_1\to X$ is eventually constant or maps
a tail into $\omega_1$ and fixes a club pointwise.
\end{lemma}

\begin{proof}
Suppose the fibre of $c\in X$ is unbounded. It is closed, hence
a club $E$. Every other fibre is closed and bounded, since two clubs
meet. If $g$ were not eventually $c$, then even after discarding
all non-$c$ fibres of the countable complement and of an arbitrary
bounded ordinal interval, points with non-$c$ ordinal values would
remain arbitrarily far out. Choose input ordinals
$\alpha_0<\beta_0<\alpha_1<\beta_1<\cdots$, with $\beta_j\in E$
and $g(\alpha_j)$ strictly increasing ordinals, starting above $c$
if $c$ is an ordinal. The two input sequences have the same
countable limit. Their images converge in $X$ to $c$ and to
$\sup_jg(\alpha_j)\in\omega_1$, respectively. These points are
distinct, even if $c$ is outside the ordinal copy. This contradicts
continuity and Hausdorffness, so $g$ is eventually $c$.

Suppose that every fibre is bounded. The complement $X\setminus\omega_1$
is countable, so the union of its fibres is bounded in $\omega_1$.
Choose $\gamma<\omega_1$ such that
\[
 g([\gamma,\omega_1))\subseteq\omega_1.
\]
The restriction to this tail is continuous as a map into the ordinal
subspace. This follows directly from the definition of its subspace
topology; no closedness of the copy in $X$ is needed.

For each $\beta<\omega_1$, choose $h(\beta)<\omega_1$ strictly larger
than every element of $g^{-1}(\{\beta\})$ and also larger than $g(\beta)$
when $g(\beta)\in\omega_1$. Such a choice is possible because the fibre
is bounded. Let
\[
 C=\{\delta>\gamma:\delta\text{ is a limit ordinal and }
                         h[\delta]\subseteq\delta\}.
\]
This is a club. For unboundedness, start above any prescribed countable
ordinal and choose a strictly increasing sequence $(\alpha_j)_{j<\omega}$
with
\[
 \alpha_{j+1}>\sup\{h(\beta):\beta<\alpha_j\}.
\]
Its supremum is still countable, is larger than the prescribed ordinal,
and is closed under $h$. Closedness of $C$ follows because, at a limit
of its members, every smaller ordinal already lies below one of them.

Fix $\delta\in C$. If $g(\delta)=\beta<\delta$, the inverse-fibre bound
would give
\[
 \delta<h(\beta)<\delta,
\]
a contradiction. Thus $g(\delta)\geq\delta$. On the other hand, for
$\gamma\leq\beta<\delta$, the forward bound gives
$g(\beta)<h(\beta)<\delta$. The interval $[0,\delta]$ is closed in the
ordinal subspace. Continuity of the tail map, applied at its limit point
$\delta$, gives $g(\delta)\leq\delta$. Hence $g(\delta)=\delta$ for all
$\delta\in C$.
\end{proof}

\section{Uniform lines and finite propagation}

We separate the finite combinatorial step from the topological
uniformization. For a globally rigid space, where continuous
self-maps are constant or the identity, the analogous conclusion for
continuous operations on finite powers is classical
\cite[p.~155]{Barkhudaryan1999}; the finite-arity, cardinality-greater-than-two
version is recorded in \cite[p.~243]{Trnkova2000}. Here only the moving coordinate lies
in a chosen club, and constant values can lie outside that club.
For a subset $C$ of a set $X$, the inclusion function
$C\to X$ is denoted by $\iota_C$.

\begin{lemma}\label{lem:propagation}
Let $C\subseteq X$ have at least three elements, and let $f:C^n\to X$
with $1\leq n<\omega$. Suppose that every coordinate line of $f$ is
constant or is $\iota_C$. Then $f$ is constant or is a coordinate
projection.
\end{lemma}

\begin{proof}
If all coordinate lines are constant, changing the coordinates one at
a time shows that $f$ has the same value at any two tuples.
Otherwise some line in a coordinate $i$ is $\iota_C$. We show that all
lines parallel to it have the same property.

Change one of the fixed coordinates, say coordinate $j\ne i$, from
$a\in C$ to $b\in C$. For each $x\in C\setminus\{a\}$, put $x$ in
coordinate $i$ and examine the line in coordinate $j$. Its value at
$a$ is $x$, which differs from $a$. Hence this line is not $\iota_C$;
it is the constant function with value $x$. The new parallel line in
coordinate $i$ therefore has value $x$ at $x$ for every
$x\in C\setminus\{a\}$. There are at least two such values, so it is
not constant and must be $\iota_C$. Repeating this argument changes
all fixed coordinates arbitrarily. Every line in coordinate $i$ is
therefore the inclusion, which says $f(x_1,\ldots,x_n)=x_i$.
For $n=1$ the assertion is immediate.
\end{proof}

This elementary step really uses three points: on $C=\{0,1\}$ the
binary minimum has constant or identity sections in each coordinate,
but is neither constant nor a projection.

\begin{lemma}[Propagation from dense test lines]\label{lem:test-lines}
Let $X$ be Hausdorff, $D$ dense in $X$, and $C\subseteq X$. Let
$f:X^n\to X$ be separately continuous and fix one of its coordinates.
If its $C$-lines in this coordinate are constant or $\iota_C$ whenever
the remaining coordinates are in $D$, the same is true with those
coordinates anywhere in $X$.
\end{lemma}

\begin{proof}
For $n=1$ there are no parameters. Suppose $n>1$. In the product $X^C$
put $\mathcal L=\{\text{constant maps } C\to X\}\cup\{\iota_C\}$.
The constant maps satisfy all the closed conditions $u(c)=u(c')$;
the singleton $\{\iota_C\}$ is also closed. Write $A\subseteq X^{n-1}$
for the tuples whose $C$-line belongs to $\mathcal L$.
Fixing all but one parameter gives a continuous map from $X$ into
$X^C$: at each $c\in C$ its evaluation is continuous by separate
continuity of $f$. Thus every one-parameter section of $A$ is closed.

By hypothesis $D^{n-1}\subseteq A$. Suppose
$X^j\times D^{n-1-j}\subseteq A$ for some $j<n-1$. Fix the first $j$
parameters arbitrarily, and those after the next in $D$. The section
in the next parameter is closed and contains $D$, hence equals $X$.
Induction proves $A=X^{n-1}$. We have used closed sections, not the
unavailable assertion that $A$ is closed in the product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose a countable dense subset $D\subseteq X$. For every $m\in I$,
every coordinate $i\leq n_m$, and every tuple in $D^{n_m-1}$ in the
other coordinates, restrict the resulting coordinate line of $f_m$ to
$\omega_1$. It is continuous. Lemma~\ref{lem:line} gives a club on
which it is constant or is the inclusion. There are only countably
many such test lines. Their clubs have a common club intersection $C$.
Thus every test line is constant or is $\iota_C$ on $C$.

Apply Lemma~\ref{lem:test-lines} to each coordinate of each $f_m$.
Every line through arbitrary fixed parameters in $X$ is now constant
or the inclusion when its moving coordinate ranges over $C$. In
particular, the hypothesis of Lemma~\ref{lem:propagation} holds on
each $C^{n_m}$. Since the club $C$ is infinite, that lemma gives the
conclusion for the original, common $C$.
\end{proof}

The constant case in fact holds on an entire tail, not merely on a club.
The nonconstant case there reduces to a unary continuous function.

\begin{proposition}\label{prop:tail}
For the countable family in Theorem~\ref{thm:main} there are a tail
$A=[\gamma,\omega_1)$ and a club $C\subseteq A$ such that each
$f_m|_{A^{n_m}}$ is either constant or has the form $g_m(x_i)$,
where $g_m:A\to\omega_1$ is continuous and fixes $C$ pointwise.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:line} to the same countably many test lines.
Pass to one tail $A$ beyond their constant or ordinal-valued cutoffs,
and to one club $C\subseteq A$ fixed by all nonconstant test lines
on that tail. For each $\alpha\in A$, choose a countable ordinal
$M(\alpha)$ bounding their nonconstant values at $\alpha$
(take zero if there are none). The test lines restricted to $A$
belong to the following closed subset of $X^A$:
\[
 \{u:u\text{ is constant on }A\}\ \cup \{u:u|_C=\iota_C,\ u(\alpha)\in[0,M(\alpha)]\ (\alpha\in A)\}.
\]
The first class is closed by Hausdorffness, and each displayed ordinal
interval is compact and hence closed in $X$, even if the full
ordinal copy is not closed. The closed-section induction of
Lemma~\ref{lem:test-lines}, now with $A$ as the input set of a line,
puts every line with arbitrary fixed parameters in this same union.

Fix $f=f_m$ of arity $n$. Its restriction to $C^n$ is constant or
a projection by Lemma~\ref{lem:propagation}. In the constant case
enlarge coordinates one at a time from $C$ to $A$: a line constant
on $C$ cannot be the inclusion there and therefore is constant on
all of $A$. This preserves that same value on $A^n$.

In the projection case let $i$ be the selected coordinate. Fix
$x_i=c\in C$; the same enlargement in the other coordinates gives
value $c$ throughout that slice of $A^n$. Thus every $i$-line with
the other coordinates in $A$ fixes $C$, so it belongs to the second
class above. When $x_i=\alpha\in A$ is fixed, all outputs therefore
lie in $[0,M(\alpha)]$. A line in any other coordinate cannot be
the inclusion on the unbounded $C$, so it is constant on $A$.
Changing finitely many such coordinates leaves the value unchanged.
Freeze them at one point of $C$ to obtain $g_m$; its continuity as
an ordinal-valued map follows from the subspace topology.
\end{proof}

If $f(x,\ldots,x)=x$ for every $x$, the nonconstant tail formula
actually gives $g_m(\alpha)=\alpha$ for all $\alpha\in A$: the
restriction is a projection on the tail power itself.

The finite-arity qualification has a different reason. Fix $x_*\in X$.
On $X^\omega$, return $x$ for a sequence eventually constant at $x$,
and $x_*$ on every other sequence. This operation is symmetric and
idempotent, and each one-coordinate line is constant, hence
continuous. Thus separate continuity by itself gives no analogous
infinite-arity conclusion, even for means.

The countable-family qualification cannot simply be dropped.
For example, take the compactification of the natural numbers with
remainder $[0,\omega_1]$ described as a Stone space in
\cite[Introduction]{BBK2014}. For every pair of distinct countable ordinals
choose a clopen set separating them, and let its characteristic
function take two fixed distinct values of $X$. These are continuous
unary maps, and there are at most $\aleph_1$ of them. On any club
at least one map takes both values, so it is neither constant there
nor the inclusion of the club.

\section{Means and quotient retractions}\label{sec:means}

An \emph{$n$-mean} on $X$ is a map $f:X^n\to X$ invariant under all
permutations of its arguments and satisfying $f(x,\ldots,x)=x$ for all
$x\in X$. We call the latter condition the diagonal law.

\begin{corollary}\label{cor:means}
Under the hypotheses on $X$ in Theorem~\ref{thm:main}, there is no
separately continuous $n$-mean for $n\geq2$. The same conclusion holds
if the diagonal law is allowed to fail at countably many points of $X$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main} to $f$. A constant restriction on $C^n$
contradicts the diagonal law at two distinct points outside the
countable exceptional set. A projection onto coordinate $i$ is not
invariant under a transposition that exchanges $i$ with another
coordinate: choose distinct values of $C$ in these two coordinates.
\end{proof}

For a symmetric operation of arity at least two, the diagonal law
cannot hold even on an \emph{unbounded} subset of $\omega_1$.
Symmetry excludes the nonconstant alternative of
Proposition~\ref{prop:tail} by testing transpositions on $C^n$.
On the whole remaining tail the operation is constant, so at most
one point of that tail satisfies the diagonal law.

Corollary~\ref{cor:means} gives a negative answer to the separately
continuous higher-arity question in \cite[Problem~1]{BBK2014}. The following criterion also covers partial permutation symmetry.
For $G\leq S_n$, a map is \emph{$G$-invariant} if
\[
 f(x_{\sigma(1)},\ldots,x_{\sigma(n)})=f(x_1,\ldots,x_n)
 \quad\text{for every }\sigma\in G.
\]
A \emph{common fixed coordinate} of $G$ is an index $i$ with
$\sigma(i)=i$ for every $\sigma\in G$.

\begin{corollary}\label{cor:fixed}
Under the hypotheses on $X$ in Theorem~\ref{thm:main}, let $n\geq1$
and $G\leq S_n$. There is a separately continuous $G$-invariant map
$f:X^n\to X$ satisfying the diagonal law if and only if $G$ has a
common fixed coordinate. In the affirmative case such a map can be
chosen jointly continuous.
\end{corollary}

\begin{proof}
The diagonal law rules out the constant option on the club cube.
If the resulting restriction is projection onto coordinate $i$,
$G$-invariance implies $x_{\sigma(i)}=x_i$ for all tuples in $C^n$ and
all $\sigma\in G$. Since $C$ has at least two elements, this forces
$\sigma(i)=i$. Conversely, projection onto a common fixed coordinate
is continuous, $G$-invariant, and satisfies the diagonal law.
\end{proof}

In the necessity direction it suffices for the diagonal law to hold
on any unbounded subset of the ordinal copy: the constant alternative
on a whole tail is impossible, so the club projection forces a fixed
coordinate. This does
not use separate continuity of a lower-arity operation obtained by
identifying variables; such an identification need not preserve
separate continuity.

The retraction viewpoint is classical: for example, the obstruction
to a continuous binary mean on the circle can be expressed as the
nonexistence of a symmetric retraction onto its diagonal
\cite{TrigosTurzanski2005}. Banakh, Bonnet and Kubi\'s use the
corresponding symmetric-power formulation for their ordinal example
\cite[Corollary~2 and Problem~2]{BBK2014}. Here it matters which
permutations act, not just how many there are.

Let $q:X^n\to X^n/G$ be the quotient map for coordinate permutations,
and let $\Delta_G(X)=\{q(x,\ldots,x):x\in X\}$ denote its diagonal
copy of $X$. The diagonal map $x\mapsto q(x,\ldots,x)$ is an embedding:
it is a continuous injection, and for each open $U\subseteq X$
the set $V=\bigcup_{i=1}^n\pi_i^{-1}(U)$ is open and $G$-invariant.
Hence $q(V)$ is open in the quotient and cuts out exactly the diagonal
image of $U$. This observation does not require Hausdorffness;
that hypothesis enters the club classification above.

\begin{corollary}\label{cor:retract}
Under the hypotheses on $X$ in Theorem~\ref{thm:main}, the subspace
$\Delta_G(X)$ is a retract of $X^n/G$ if and only if $G\leq S_n$ has
a common fixed coordinate.
\end{corollary}

\begin{proof}
Compose a retraction with $q$ and the inverse of the diagonal embedding.
This gives a continuous $G$-invariant map $X^n\to X$ satisfying the
diagonal law, so Corollary~\ref{cor:fixed} gives the necessity.
Conversely, a projection onto a fixed coordinate factors continuously
through $q$. Following the factor map by the diagonal embedding gives
the required retraction.
\end{proof}

The existential formulation in \cite[Problem~2]{BBK2014} allows a
nontrivial group with a fixed coordinate. For example, at arity three
the subgroup generated by the transposition $(12)$ fixes coordinate
three, and the third projection gives the retraction on any Hausdorff
space. Corollary~\ref{cor:retract} supplies the obstruction for every
group without a common fixed coordinate, including intransitive groups. For example, the group generated by
$(12)(34)$ on four coordinates has two orbits but no fixed coordinate;
unlike the three-coordinate example, it does not admit a retraction.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical research investigations directed by the author. OpenAI's GPT-6 Pro was used in earlier manuscript preparation, and GPT-6.2 Astra was used in further literature review and revision.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}